\documentclass[11pt,reqno,a4paper]{amsart}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb}
\usepackage[textwidth=6.12in,textheight=8.65in,centering]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The cubic bound for additive complements of sets of prime-like growth},
  pdfauthor={Wren Aquila},pdfsubject={Additive number theory}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\PP}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}
\title[The cubic bound for additive complements]{The cubic bound for additive complements of sets of prime-like growth}
\author{Wren Aquila}
\date{9 December 2026}

\begin{document}
\begin{abstract}
If $A(x)\sim cx/\log x$ with $c>0$, there is a set $B$ with
$B(x)=o((\log x)^3)$ such that every sufficiently large integer belongs
to $A+B$. The rate of this improvement on Lorentz's bound depends on $A$.
For every function $\omega(x)\to\infty$ there is a subset $A$ of the
primes of relative density one for which every such $B$ satisfies
$B(x)\gg(\log x)^3/\omega(x)$
at all sufficiently large $x$. The same obstruction holds for coverage
of either parity alone. A separate result gives sharp leading constants
when the counting function approximates a smooth main term with a
prescribed error.
\end{abstract}
\maketitle

\section{The cubic bound}\label{sec:intro}

For a set $S\subseteq\Z_{\ge0}$, write $S(x)=|S\cap[0,x]|$.
A \emph{cofinite complement} of $A$ is a set $B\subseteq\Z_{\ge0}$ for
which $A+B$ contains every sufficiently large integer. We say that $B$
\emph{covers one parity} with $A$ if, for some $r\in\{0,1\}$, every
sufficiently large $n\equiv r\pmod 2$ belongs to $A+B$. Let $\PP$ denote
the primes and $\pi(x)=\PP(x)$. Translating $B$ by one gives the same
cofinite bounds with positive shifts. All logarithms are natural.

Lorentz proved that every infinite $A$ has a cofinite complement with
\begin{equation}\label{eq:lorentz}
 B(x)\ll\sum_{k\le x}\frac{\log A(k)}{A(k)}.
\end{equation}
Here $k$ runs over the positive integers, a term with $A(k)=0$ is
read as $1$, and the implied constant is absolute. He suggested that this
bound should be best possible given only the growth of $A$
\cite[Theorem 1 and pp.~840--841]{lorentz}. For $A(x)\sim cx/\log x$
the sum is asymptotic to $(\log x)^3/(3c)$. Our first two theorems
describe exactly how far this cubic estimate can be improved for the
whole class.

\begin{theorem}\label{thm:upper}
For every $A\subseteq\Z_{\ge0}$ with $A(x)\sim cx/\log x$, where
$c>0$ is fixed, there is a cofinite complement $B$ with
$B(x)=o((\log x)^3)$.
\end{theorem}

\begin{theorem}\label{thm:lower}
For every eventually positive function $\omega$ with $\omega(x)\to\infty$
there is an $A\subseteq\PP$ with $A(x)/\pi(x)\to1$ such that every
$B\subseteq\Z_{\ge0}$ covering one parity with $A$ satisfies
\begin{equation}\label{eq:lower}
 B(x)\gg \frac{(\log x)^3}{\omega(x)}
 \qquad\text{for every sufficiently large }x.
\end{equation}
The same $A$ works for both choices of parity. The starting height may
depend on $B$.
\end{theorem}

In particular, given any proposed common divisor $h(x)\to\infty$, apply
Theorem~\ref{thm:lower} with $\omega=\sqrt h$. Then for every cofinite
complement of this $A$, the ratio of $B(x)$ to $(\log x)^3/h(x)$ tends
to infinity.

\begin{corollary}\label{cor:variants}
There is an $A\subseteq\PP$ such that for every fixed $M>0$,
$\pi(x)-A(x)\ll_M x/(\log x)^M$, and every $B$ covering one parity
with $A$ has
\[
 B(x)\gg \frac{(\log x)^3}{(\log\log x)^4}.
\]
Also, for each fixed $0<\eta<1$ there is an $A\subseteq\PP$ with
$\liminf A(x)/\pi(x)\ge1-\eta$ for which every such $B$ satisfies
$B(x)\gg_\eta(\log x)^3$. This latter $A$ has a cofinite complement
of size $O_\eta((\log x)^3)$.
\end{corollary}

In the first example the deleted primes even have a convergent sum of
reciprocals, by partial summation with $M=2$.

The obstruction in Theorem~\ref{thm:lower} extends to each fixed
coefficient $c>0$ in $A_c(x)\sim cx/\log x$. For $c\le1$, take the
elements of $A$ with indices $\lceil j/c\rceil$, $j\ge1$. Then
$A_c(x)=\lfloor cA(x)\rfloor$, and every $B$ covering one parity with
$A_c$ covers it with $A$. For $c>1$, Euler's product gives a primorial
$q$ with $q/\varphi(q)\ge c$. Write
$I_j=[jq,(j+1)q)\cap\Z$ and $t_j=\lfloor cA(jq-1)\rfloor$.
For each $j\ge2$, place $t_{j+1}-t_j$ points of $A_c$
in $I_{j+1}$. The preceding block $I_j$ contains at most $\varphi(q)$
primes, so this quota is at most $q$ and is positive only if $I_j$
meets $A$. The counts telescope to $A_c(x)=cA(x)+O_q(1)$, and
$A_c\subseteq A+D$ for $D=\{1,\ldots,2q\}$. If $B$ covers one parity
with $A_c$, then $B+D$ covers it with $A$. Since $(B+D)(x)\le2qB(x)$,
\eqref{eq:lower} follows for $A_c$ with an implied constant depending on $c$.

\subsection*{The primes and Erd\H{o}s problem 32}
For the full set of primes, Erd\H{o}s obtained a cofinite complement
with $B(x)\ll(\log x)^2$. In his lemma at height $x$ he samples one set
of shifts for a whole interval of targets, using the Hoheisel--Ingham
lower bound for primes in intervals of length comparable to $x^{5/8}$
\cite[Theorem 1 and p.~848]{erdos54}. For sets
of positive lower density his Theorem~2 gives an example forcing
$B(x)\gg(\log x)^2$. He uses gaps to require disjoint ranges of
summands, selects disjoint translates within each range, and sums the
probability of coverage over the proposed sets of shifts
\cite[pp.~848--851]{erdos54}. Erd\H{o}s added that when
$A(n)>n^{1-\varepsilon}$ for sufficiently small $\varepsilon>0$,
the same method gives sharpness of \eqref{eq:lorentz} ``under fairly
general conditions,'' which he left unspecified \cite[p.~851]{erdos54}.
He later called the bound ``surprisingly close to being best possible''
\cite[\S12, p.~133]{erdos73}. Under the exact asymptotic
$A(x)\sim cx/\log x$, Theorem~\ref{thm:upper} saves a factor tending to
infinity for each $A$. Theorem~\ref{thm:lower} rules out any common
such factor even at relative density one inside the primes. Corollary~\ref{cor:variants}
quantifies the deletions and gives the full cubic order at relative
lower density arbitrarily close to one.

Kolountzakis studied independent
random subsets of the integers with inclusion probability $1/\log n$.
Almost surely they have counting function asymptotic to $x/\log x$
and every cofinite complement satisfies
$\liminf B(x)/(\log x)^2\ge1$
\cite[Theorem 2 and Corollary 1]{kol}. In Theorem~\ref{thm:lower},
deleting a vanishing proportion of the actual primes forces nearly
cubic growth.

Erd\H{o}s asked about a cofinite $o((\log x)^2)$ complement of the full
primes in \cite[\S4, pp.~132--133]{erdos56} and again in
\cite[\S12, p.~133]{erdos73}. The page for problem~32 lists three
questions \cite{bloom}. The existence of a
cofinite complement with $B(x)=o((\log x)^2)$ remains open
unconditionally. Radomskii's 2026 preprint rules out $B(x)=O(\log x)$
by showing that every cofinite complement satisfies
$B(x)\gg\log x\log\log x$ \cite[Theorem 1.2]{rad}. The answer to the
lower-limit question is affirmative. Ruzsa had already proved
$\liminf B(x)/\log x\ge e^{\gamma_E}>1$, where $\gamma_E$ is Euler's
constant \cite[Theorem 2]{ruzsa}. Henriksson's preprint states that a
particular set has size $\asymp(\log x)^{1+\log 12/\log 23}$ and that
it gives cofinite coverage under the Hou--Zeng hypothesis that every
integer greater than $4$ has the form $p+F_i+C_j$ with $p$ an odd
prime, $F_i$ a Fibonacci number with $i\ge1$, and $C_j$ a Catalan
number with $j\ge0$ \cite[Theorem 1]{henriksson}.

For sumsets of natural density one, Wolke obtained
$B(x)\ll h(x)\log x\log\log x$ for every prescribed $h(x)\to\infty$
\cite{wolke}, \cite[p.~1]{kol}. Kolountzakis removed the factor $h(x)$
\cite[Theorem 1]{kol}, and Ruzsa obtained $B(x)\ll\omega(x)\log x$ for
every prescribed $\omega(x)\to\infty$ \cite[Theorem 1(b)]{ruzsa}.
In Section~\ref{sec:upper} the convergence rate of $A(x)\log x/x$
determines how many targets one block of shifts can cover.
Section~\ref{sec:lower} builds gaps in a subset of the primes so that
each gap requires fresh shifts. Independent deletions between the gaps
force many shifts in each range. Section~\ref{sec:constants} treats
the separate question of a specified counting error.

\section{A complement for each counting asymptotic}\label{sec:upper}

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
Write $\delta(T)=\sup_{y\ge T/3}|A(y)\log y/(cy)-1|$. Choose
$s(T)\to\infty$ with $s(T)\le\sqrt{\log T}$ and
$e^{s(T)}\delta(T)\to0$. For example, take the smaller of
$\sqrt{\log T}$ and $\tfrac12\log(1/\delta(T))$, interpreting the
second term as infinity when $\delta(T)=0$. Put $V=\lfloor T/4\rfloor$.
For each integer $T\le n\le Te^{s(T)}$, the number of good shifts
$b\in[V,2V)\cap\Z$ equals $A(n-V)-A(n-2V)$. Both endpoints exceed
$T/3$. Throughout the range the derivative of $y/\log y$ is
$(1+o(1))/\log T$, and the two endpoint errors total
$O_c(Te^{s(T)}\delta(T)/\log T)=o(V/\log T)$. Thus the number of
good shifts is at least $cV/(2\log T)$ for all large $T$, uniformly in $n$.

Choose $\lceil C_c(\log T)^2\rceil$ shifts independently and uniformly
from this interval. For $C_c$ sufficiently large the probability of
missing any fixed $n$ is at most $T^{-3}$. There are fewer than $T^2$
targets. Hence some choice covers them all. Starting at a large $T_1$,
iterate $T_{j+1}=T_je^{s(T_j)}$ and take the union of the chosen shifts.
The resulting set covers every integer from $T_1$ onwards. Consecutive
values of $\log T_j$ have gaps tending to infinity, so
$\#\{j:\log T_j\le L\}=o(L)$. A contributing interval below $x$
has $T_j\le 5x$ for large $x$, and costs $O_c((\log(5x))^2)$ shifts.
This proves the claimed bound.
\end{proof}

\section{Subsets of the primes that require many shifts}\label{sec:lower}

We first thin the primes at random. The estimate below holds for all
finite sets of shifts at once, so a complement may be chosen after the
thinning is known.

\begin{lemma}\label{lem:deletion}
Fix a nondecreasing function $g(x)\ge1$.
Delete each prime $p$ independently with probability $e^{-g(p)}$ and
write $P_0$ for the retained set. There are absolute constants
$a,b,C>0$ with the following almost sure property. For all sufficiently
large integers $X$, let $I\subset[X/2,X]$ consist of $H\ge\sqrt X$
consecutive integers and let $D\subset[0,X]\cap\Z$ have $m$ elements,
where $m\le a(\log H)^2/g(X)$. For each $r\in\{0,1\}$,
\begin{equation}\label{eq:miss}
 \#\{n\in I:n\equiv r\pmod2,\ n\notin P_0+D\}
 \ \ge\ \frac{bH}{1+m^2}\exp\!\left(-\frac{Cmg(X)}{\log H}\right).
\end{equation}
\end{lemma}

\begin{proof}
Every interval of $H\ge2$ consecutive integers contains $O(H/\log H)$
positive primes, uniformly in its position. This follows from the
Brun--Titchmarsh inequality with modulus one
\cite[Theorem 2, (1.12)]{mv}. An interval crossing zero is bounded
by the initial interval of length $H$. Summing over $b\in D$, we find
that at least $H/4$ targets of the prescribed parity have at most
$Cm/\log H$ candidate primes in $n-D$, for an absolute $C$ and all
large $H$. This includes $m=0$. From these targets greedily select
at least $H/(4(1+m^2))$ with disjoint sets of candidates. A conflict
between two targets requires their difference to belong to $D-D$.
Each selected target is missed with probability at least
$\rho=\exp(-Cmg(X)/\log H)$, since each prime candidate is at most $X$.
These events are independent. The lower Chernoff bound shows that at
least half the indicated lower bound on their mean are missed, except
with probability at most $\exp(-b' H\rho/(1+m^2))$ for an absolute $b'>0$.
Take $Ca<1/4$. The bound on $m$ gives $\rho\ge H^{-Ca}$, and $g\ge1$
gives $m\le a(\log H)^2$. Thus the last probability is at most
$\exp(-\sqrt H)$ eventually. At height $X$ there are at most
$2(X+2)^{3+O((\log X)^2)}$ choices of parity, interval and shifts.
The resulting failure probabilities are summable over integer $X$.
Borel--Cantelli proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lower} and Corollary~\ref{cor:variants}]
Let $s$ be nondecreasing with $1\le s(t)\le t^{1/4}$ and
$s(2t)\le2s(t)$ for all sufficiently large $t$. We allow $s$ to be
constant. Apply Lemma~\ref{lem:deletion} to $g(x)=s(\log x)$, extending
$g$ at small arguments. Start with a large $\ell_1$ and define
\begin{equation}\label{eq:gaps}
 \ell_{j+1}=\ell_j+2s(\ell_j)+4,\qquad
 Y_j=\lfloor e^{\ell_j}\rfloor,\qquad
 H_j=\lfloor Y_j e^{-s(\ell_j)}\rfloor .
\end{equation}
Remove from $P_0$ every prime in $[Y_j-H_j,Y_j+H_j]$ for every $j$,
and call the resulting set $A$.

On targets $n\in[Y_j,Y_j+H_j]$ a shift $0\le b\le H_j$ leaves a
remainder in the deleted interval. A shift $b>Y_j+H_j$ gives a
negative remainder. Thus all usable shifts lie in
$F_j=(H_j,Y_j+H_j]\cap\Z$. These ranges are disjoint for all large
$j$. Indeed $\ell_{j+1}\le2\ell_j$, so
$H_{j+1}\ge e^{\ell_{j+1}-2s(\ell_j)}-2=e^{\ell_j+4}-2>Y_j+H_j$.

Suppose $B$ covers one parity with $A$. At $X_j=Y_j+H_j$ the target
interval has length $H_j+1\ge\sqrt{X_j}$, with
$\log(H_j+1)\sim\ell_j$ and $g(X_j)\le 2s(\ell_j)$. If
$|B\cap F_j|\le a'\ell_j^2/s(\ell_j)$ for sufficiently small absolute
$a'>0$, \eqref{eq:miss} supplies an integer of this parity outside
$P_0+(B\cap F_j)$. It is also outside $A+B$. Thus for all sufficiently
large $j$ each disjoint $F_j$ costs at least $a'\ell_j^2/s(\ell_j)$
shifts. For $L=\log x$, the range $L/2\le\ell_j\le3L/4$ contains
$\gg L/s(L)$ indices by \eqref{eq:gaps}. All their shifts lie below $x$.
Consequently
\begin{equation}\label{eq:profile}
 B(x)\gg L^3/s(L)^2 \qquad(x\text{ sufficiently large}).
\end{equation}

It remains to count the removed primes, including intervals only partly
below $x$. The mean number of random deletions through $x$ is
$O(\sqrt x+xe^{-s(L/2)}/L)$ by splitting the primes at $\sqrt x$.
Call the expression in parentheses $U(x)$. It grows as $x^{1-o(1)}$.
For the deletion count $Z$ we have $\E e^Z\le\exp((e-1)\E Z)$.
This gives $Z\ll U(x)$ almost surely at every sufficiently large dyadic
$x$. Using the next dyadic endpoint changes the bound by at most an
absolute factor since $s$ is nondecreasing.

Every gap contributing below $x$ has $Y_j\le2x$ eventually. The centers
below $\sqrt x$ cost $O(\sqrt x)$ by geometric spacing. For larger
centers, $\log H_j\gg L$ and $s(\ell_j)\ge s(L/2)$. The interval prime
bound used in Lemma~\ref{lem:deletion} charges the entire gap at most
$O(Y_je^{-s(L/2)}/L)$ primes. Summing $Y_j$ up to $2x$ costs $O(x)$.
We have proved, with an absolute implied constant, that
\begin{equation}\label{eq:deletions}
 \pi(x)-A(x)\ll \sqrt x+\frac{x}{\log x}e^{-s((\log x)/2)} .
\end{equation}

For Theorem~\ref{thm:lower}, choose $s(t)\to\infty$ so slowly that
$s(t)^2\le\inf_{u\ge e^t}\omega(u)$ eventually. For instance, take
$s(t)=j$ on successive intervals $[t_j,t_{j+1})$, choosing $t_j\ge j^4$
with $t_{j+1}\ge4t_j$ and $\omega(u)\ge j^2$ throughout $u\ge e^{t_j}$.
Then \eqref{eq:deletions} and the prime number theorem give
$A(x)\sim\pi(x)$, and \eqref{eq:profile} gives \eqref{eq:lower}.
For the first part of Corollary~\ref{cor:variants} use
$s(t)=(\log t)^2$ eventually. For the second take $s(t)=s_0$ constant,
large enough that \eqref{eq:deletions} costs at most a fraction $\eta$
in the limit. Formula~\eqref{eq:profile} gives the cubic lower bound
and \eqref{eq:lorentz} supplies the matching upper bound.
\end{proof}

\clearpage
\section{Sharp constants under a counting error}\label{sec:constants}

We now prescribe the accuracy of an entire counting function. The
following result has its own upper construction and matching examples.
Fix $\kappa\ge0$ and $c>0$, with $c<1$ when $\kappa=0$, and put
\begin{equation}\label{eq:smooth}
 F(x)=c\int_3^x\frac{\dd t}{(\log t)^\kappa},\qquad
 p=\kappa+1,\qquad
 d=\begin{cases}c&\text{if }\kappa>0,\\
                  -\log(1-c)&\text{if }\kappa=0.
   \end{cases}
\end{equation}
All counting errors below hold through every sufficiently large real
$x$. Write $L=\log x$.

\begin{theorem}\label{thm:constants}
For $F,p,d$ as in \eqref{eq:smooth}, the following statements hold for
sets $A,B\subseteq\Z_{\ge0}$.
\begin{enumerate}
\item\label{part:power}
Fix $0<\gamma<1$ and set $C_\gamma=1/[d(1-\gamma^p)]$.
Every $A$ with $A(x)-F(x)=O(x^\gamma)$ has a cofinite complement
with $\limsup B(x)/L^p\le C_\gamma$.
There is an $A$ with $A(x)-F(x)=O(x^\gamma/L^\kappa)$ such that
$\liminf B(x)/L^p\ge C_\gamma$ for every $B$ covering one parity with $A$.
\item\label{part:subpower}
Suppose $A(x)-F(x)=O_\delta(x^\delta)$ for every fixed $\delta>0$.
Then $A$ has a cofinite complement with $\limsup B(x)/L^p\le 1/d$.
There is an $A$ with $A(x)-F(x)=O(\log x)$ for which every $B$
covering one parity with $A$ satisfies $\liminf B(x)/L^p\ge1/d$.
\item\label{part:small}
Every $A$ with $A(x)-F(x)=o(\log x)$ has a cofinite complement
with $B(x)=o(L^p)$.
\end{enumerate}
\end{theorem}

For example, when $\kappa=c=1$, the sharp coefficient of $(\log x)^2$
at error $O(x^\gamma)$ is $1/(1-\gamma^2)$. It comes from the shifts
whose logarithms lie between $\gamma\log x$ and $\log x$. In the lower
construction, a positive cost in this range is forced at each height
and then summed over the smaller heights.

In Kolountzakis's independent model with $\Pr(n\in A)=1/\log n$
for $n\ge4$, the mean count is $F(n)+O(1)$ when $\kappa=c=1$.
The Chernoff bound gives
$\Pr(|A(n)-\E A(n)|>4\sqrt n)\le2n^{-2}$ for all large $n$,
since $\E A(n)\sim n/\log n$. Thus $A(x)-F(x)=O(\sqrt x)$ almost surely.
For almost every such $A$, every cofinite complement has
$\liminf B(x)/L^2\ge1$ by \cite[Corollary 1]{kol}. Part~\ref{part:power}
at $\gamma=1/2$ gives a cofinite complement with $\limsup B(x)/L^2\le4/3$.
The lower example in part~\ref{part:subpower} gives the same lower
coefficient $1=1/d$ with counting error $O(\log x)$.

\subsection{A common choice of shifts for all heights}\label{sec:sample}
We prove both upper bounds in parts~\ref{part:power} and~\ref{part:subpower}.
For the full primes, Erd\H{o}s sampled a single random sequence with
inclusion probabilities proportional to $(\log b)/b$ and applied
Borel--Cantelli to cover all sufficiently large targets
\cite[\S4, p.~133]{erdos56}. Here the number of draws in each band
determines the leading coefficient.
Let $\gamma=0$ denote the subpower hypothesis in part~\ref{part:subpower}
and put $C_0=1/d$. For large integer $j$, shifts will be drawn uniformly
with replacement from $[e^j,2e^j)\cap\Z$. For a target $n$ put
$L=\log n$ and use the bands with
\[
 u(L)\le j\le L-\sqrt L,\qquad
 u(L)=\begin{cases}
 \gamma L+\sqrt L& (\gamma>0),\\
 2e_0(L)L+\sqrt L& (\gamma=0),
 \end{cases}
\]
where in the second case
$e_0(L)=\sup_{y\ge e^{L/2}}\log(2+|A(y)-F(y)|)/\log y\to0$.
Every possible remainder is $n(1+o(1))$. The increment of $F$ between
the two counting endpoints is $(c+o(1))e^j/L^\kappa$.
For $\gamma>0$ the endpoint errors total $O(n^\gamma)$.
For $\gamma=0$ they total $O(\exp(e_0(L)L))$. In both cases this is
$o(e^j/L^\kappa)$ uniformly in the retained $j$. The negative logarithm
of the probability of missing $n$ on one draw is therefore at least
$(1-o(1))d/L^{p-1}$. When $\kappa=0$ this uses the exact logarithm
of the miss probability at positive density.

The sum of $(j+1)^p-j^p$ over these consecutive bands telescopes to
$(1-\gamma^p+o(1))L^p$. To realize the limiting constant in a single
set, choose a nonincreasing $e(t)\to0$ which bounds the nonnegative
relative deficits in both this last estimate and the single-draw
estimate at every $L\ge t$. Enlarge it by $t^{-1/2}$. For a fixed
large integer $J$ put
\[
 v(t)=4\sqrt{e(t)}+\frac{1}{\sqrt{\log(2+t)}},\qquad
 M(t)=C_\gamma p\int_J^t u^{p-1}(1+v(u))\dd u .
\]
Independently for every $j\ge J$, take
$\lfloor M(j+1)\rfloor-\lfloor M(j)\rfloor$ draws in its band.
Every retained unit cell ends before $L$, so its slack is at least
$v(L)$. Telescoping the floors costs at most one draw. The negative
logarithm of the probability of missing $n$ is consequently at least
\[
 \frac{d(1-e(L))}{L^{p-1}}
 \left(C_\gamma(1-\gamma^p)L^p(1-e(L))(1+v(L))-1\right)
 \ \ge\ L(1+v(L)/2)
\]
for all sufficiently large $n$. These failure probabilities are summable
since $Lv(L)\gg L/\sqrt{\log(2+L)}$. Almost surely all sufficiently
large targets are covered. The number of distinct shifts through $x$
is at most $M(\lfloor\log x\rfloor+1)+O(1)=(C_\gamma+o(1))(\log x)^p$.

\subsection{A matching example for a power error}\label{sec:quota}
Fix $0<\gamma<1$. Partition the integers above a large starting point
into consecutive blocks $[y,y+K_y)$ with $K_y=\lfloor y^\gamma\rfloor$.
Leave the first $w_y=\lfloor K_y/(\log y)^2\rfloor$ positions empty.
From the remaining positions choose uniformly a subset of exactly
\begin{equation}\label{eq:quota}
 q_y=\lfloor F(y+K_y-1)\rfloor-\lfloor F(y-1)\rfloor
\end{equation}
points, independently between blocks. Since
$q_y\sim cK_y/(\log y)^\kappa$, there is enough room even when
$\kappa=0$, where $c<1$. The completed quotas telescope. In a partial
block both the count and the increase of $F$ lie between zero and
$q_y+O(1)$. Thus every resulting $A$ satisfies
$A(x)-F(x)=O(x^\gamma/(\log x)^\kappa)$, including between integers.

At each large integer $X$ write $L=\log X$ and
\begin{equation}\label{eq:h}
 h(X)=\left\lfloor 2^{-\gamma-3}X^\gamma/L^2\right\rfloor .
\end{equation}
In every block wholly inside $[X/2,X]$ take the last half of its
empty prefix as targets. The full blocks occupy $X/2-O(X^\gamma)$
positions, and $w_y\asymp K_y/L^2$ there. Therefore each parity has
$\gg X/L^2$ targets. For every such $n$, shifts through $h(X)$ keep
$n-b$ inside the empty prefix. This follows from
$w_y/2\ge 2^{-\gamma-2}X^\gamma/L^2$ for large $X$.

Fix $0<\varepsilon<1$ and test any $D\subset(h(X),X]\cap\Z$ with
$m=|D|\le (1-\varepsilon)L^p/d$. Discard targets for which
$0\le n-b\le X/L^{p+5}$ for some $b\in D$. There are at most
$m(1+X/L^{p+5})=o(X/L^2)$ such targets. Every remaining positive
remainder lies in a block with $y\ge X/(2L^{p+5})$. Hence
$\log y=L+O(\log L)$, uniformly, and $K_y$ exceeds every fixed power
of $L$. Within one block, after $r\le m$ prescribed available sites
have been omitted, the next available site has conditional inclusion
probability $q_y/(K_y-w_y-r)\le(c+o(1))/L^\kappa$. For $\kappa=0$
the corresponding negative logarithm of the omission probability is
at most $d+o(1)$. For $\kappa>0$ it is at most
$(d+o(1))/L^\kappa$. Multiplying the omission probabilities gives,
for each remaining target,
\begin{equation}\label{eq:rowmiss}
 \Pr(n\notin A+D)\ge \exp(-(1-\varepsilon+o(1))L).
\end{equation}
The error is uniform in the target and the shifts. Unavailable
positions cost nothing in this product.

Here disjoint sets of remainders can lie in the same quota block.
For a uniform fixed-size subset, increasing functions $f,g$ on
disjoint sets of coordinates have nonpositive covariance. Indeed,
condition on the number $t$ selected in the coordinates of $f$.
The selections inside and outside are then independent. The conditional
mean of $f$ increases with $t$ and the conditional mean of $g$
decreases, by coupling fixed-size subsets with initial segments of
a uniform ordering. These opposite monotonicities give nonpositive
covariance, as seen by taking two independent copies of $t$.
Independent products preserve the property. Condition on the first
factor and apply the inequality in the second. The two conditional
means are increasing functions on disjoint coordinates of the first,
where the inequality applies again. Induction proves the assertion
for all blocks touched. In particular, for disjoint sets of tested
sites, the probability that all are hit is at most the product of
their hit probabilities.

Greedily retain targets of one parity with pairwise disjoint sets of
tested sites. A difference in $D-D$ is required for a conflict, so
$\gg X/(L^2(1+m^2))$ targets remain. By \eqref{eq:rowmiss} and the
preceding covariance inequality, the probability of hitting every one
is at most $\exp(-X^{\varepsilon/3})$ for large $X$. There are at most
$(X+2)^{1+\lfloor(1-\varepsilon)L^p/d\rfloor}$ choices of $D$.
The logarithm of this number is $O(L^{p+1})$. Summing the failure
probabilities over all integer $X$ and both parities and intersecting the
probability-one conclusions for rational $\varepsilon\downarrow0$
gives a single $A$. For any $B$ covering one parity with this $A$,
use $D=B\cap(h(X),X]$ to obtain
\begin{equation}\label{eq:local}
 B(X)-B(h(X))\ge (1-o(1))(\log X)^p/d .
\end{equation}
For fixed $i$, $\log(h^{\circ i}(X))=(\gamma^i+o(1))\log X$ by
\eqref{eq:h}. Sum \eqref{eq:local} over a fixed number $k$ of these
successive heights. The lower limit of $B(X)/(\log X)^p$ is at least
$d^{-1}\sum_{i=0}^{k-1}\gamma^{ip}$. Passing from integers to real
heights preserves the bound. Letting $k\to\infty$ proves the matching
constant in part~\ref{part:power}.

\subsection{A matching example with logarithmic error}\label{sec:logerror}
Use consecutive blocks as above, now with
$K_y=\lfloor(\log y)^{p+1/2}\rfloor$ and quota \eqref{eq:quota}.
There are no compulsory empty positions. In each block write $S_y(u)$
for the number of selected sites among its first $u$ positions. Sample
a uniform quota subset conditional on
\begin{equation}\label{eq:prefix}
 |S_y(u)-u q_y/K_y|\le D_0\log y \qquad(0\le u\le K_y)
\end{equation}
for a large fixed $D_0$ chosen below. The conditioning event is feasible
by rounding the successive multiples $u q_y/K_y$ down to integers.
Blocks are sampled independently. We have
$q_y\sim c(\log y)^{3/2}$. At every partial endpoint the difference
between $u q_y/K_y$ and the corresponding increase of $F$ is
$O(1+K_y^2/y)=O(1)$, by the bound $O_{c,\kappa}(1/y)$ on $F''$
across the block. Telescoping the quotas now gives $A(x)-F(x)=O(\log x)$
for every outcome.

At integer height $X$ fix the same $\varepsilon$ and any
$D\subset[0,X]\cap\Z$ with $m\le (1-\varepsilon)L^p/d$, where
$L=\log X$. Of the targets on either parity in $[X/2,X]$, discard the
ones encountering $0\le n-b\le X/L^{p+5}$ as before. A positive
proportion remain and all their touched blocks have $\log y=L+O(\log L)$.
For a single target, first use \emph{unconditioned} quotas. Now
$m/K_y=O(L^{-1/2})$, so $q_y/(K_y-r)\le(c+o(1))/L^\kappa$ after at
most $r\le m$ omissions. The same multiplication gives \eqref{eq:rowmiss}
in this unconditioned law.

Given the omissions in a block, let $r_y$ be their number and $r_u$
the number in its first $u$ positions. The $q_y$ marks form a uniform
sample of the $K_y-r_y$ available positions. Its mean prefix count is
$q_y(u-r_u)/(K_y-r_y)$, which differs from $u q_y/K_y$ by at most
$2q_y r_y/K_y=O_{c,\kappa}(L)$. Choose a fixed $D_0$ so that this
displacement leaves at least $L$ of slack in \eqref{eq:prefix} at every
sufficiently large $X$, uniformly in $\varepsilon$. Apply Hoeffding's
inequality for sampling without replacement, using the \emph{marks} as
the $q_y$ draws and membership in the available prefix as the
zero-one observable \cite[Theorems 2 and 4, pp.~16, 28]{hoeffding}. The conditional
probability of breaking the prefix bound at a given $u$ is at most
$2\exp(-2L^2/q_y)\le 2\exp(-c_1\sqrt L)$ for some $c_1>0$.
Put $K_* = \max_{y\le X}K_y=O(L^{p+1/2})$, taking the maximum over
block starts. At most $m$ blocks and $O(mK_*)$ prefixes in them are
tested. Let $E$ be the event that all their prefix conditions hold and
$U$ the event of the row omissions, in the unconditioned law. The number
of prefixes is polynomial in $L$, so $\Pr(E\mid U)=1-o(1)$. Thus
\[
 \Pr(U\mid E)=\Pr(U)\frac{\Pr(E\mid U)}{\Pr(E)}
       \ge (1-o(1))\Pr(U).
\]
Untouched blocks are independent. This proves \eqref{eq:rowmiss} in the
required law.

In this construction we can retain rows touching disjoint \emph{blocks}.
For each retained row and each ordered pair of shifts, at most
$K_*$ other targets can use the same block through those shifts.
The greedy loss is at most $1+m^2 K_*$, polynomial in $L$.
The retained rows have independent hit events. The probability that
$D$ covers the parity is again at most $\exp(-X^{\varepsilon/3})$.
The same summation over $X,D$, parities and rational $\varepsilon$
gives one $A$ for which every eventual parity cover satisfies
$\liminf B(x)/(\log x)^p\ge1/d$. This proves the lower bound in
part~\ref{part:subpower}.

\subsection{Errors smaller than one logarithm}\label{sec:small}
For part~\ref{part:small} let $t=\log T$ and set
$\delta_T=\sup_{y\ge T/3}|A(y)-F(y)|/\log y=o(1)$.
On the stage $T\le n\le T^{11/10}$ take a consecutive interval of shifts
beginning at $\lfloor T/4\rfloor$ and containing
\[
 k_T=\left\lceil C_{c,\kappa}t^\kappa(1+t\sqrt{\delta_T})\right\rceil+1
\]
integers. The interval of remainders has both counting endpoints
between $T/3$ and $T^{11/10}$ for large $T$, since $k_T$ is
polylogarithmic in $T$. Its increase of $F$ is at least
$c k_T/(1.1t)^\kappa$, while the total endpoint error is at most
$2.2t\delta_T$. With a sufficiently large fixed $C_{c,\kappa}$ the
difference is positive, so every target in the stage is covered.
Here $k_T=o(t^p)$. Iterate $T\mapsto T^{11/10}$. Only stages with
$T\le 5x$ contribute shifts below $x$ and their logarithms grow
geometrically. The sum of their costs is $o((\log x)^p)$, as required.


\begin{thebibliography}{99}
\bibitem{bloom}
T. F. Bloom, \href{https://www.erdosproblems.com/32}{Erd\H{o}s problem
\#32}, accessed 4 December 2026.
\bibitem{erdos54}
P. Erd\H{o}s, \href{https://www.renyi.hu/~p_erdos/1954-09.pdf}{Some
results on additive number theory}, \emph{Proc. Amer. Math. Soc.}
\textbf{5} (1954), 847--853.
\bibitem{erdos56}
P. Erd\H{o}s, \href{https://users.renyi.hu/~p_erdos/1956-17.pdf}{Problems
and results in additive number theory}, in \emph{Colloque sur la
th\'eorie des nombres} (Bruxelles, 1955), 1956, 127--137.
\bibitem{erdos73}
P. Erd\H{o}s, \href{https://www.renyi.hu/~p_erdos/1973-21.pdf}{Problems
and results on combinatorial number theory}, in \emph{A Survey of
Combinatorial Theory}, North-Holland, Amsterdam, 1973, 117--138.
\bibitem{henriksson}
A. Henriksson, \href{https://zenodo.org/records/24762758/files/Catalan_prime_complements.pdf}{A thin additive complement to the primes from Fibonacci and
Catalan numbers}, preprint, 2 December 2026, Zenodo 24762758.
\bibitem{hoeffding}
W. Hoeffding, \href{https://www.cs.rpi.edu/academics/courses/spring06/random/hoefding.pdf}{Probability
inequalities for sums of bounded random variables}, \emph{J. Amer. Statist.
Assoc.} \textbf{58} (1963), 13--30.
\bibitem{kol}
M. N. Kolountzakis,
\href{https://matwbn.icm.edu.pl/ksiazki/aa/aa77/aa7711.pdf}{On the additive complements of the primes and sets of similar growth},
\emph{Acta Arith.} \textbf{77} (1996), 1--8.
\bibitem{lorentz}
G. G. Lorentz,
\href{https://www.ams.org/journals/proc/1954-005-05/S0002-9939-1954-0063389-3/S0002-9939-1954-0063389-3.pdf}{On a problem
of additive number theory}, \emph{Proc. Amer. Math. Soc.} \textbf{5}
(1954), 838--841.
\bibitem{mv}
H. L. Montgomery and R. C. Vaughan,
\href{https://personal.science.psu.edu/rcv4/personal/Publications/large_sieve.pdf}{The large sieve}, \emph{Mathematika} \textbf{20} (1973), 119--134.
\bibitem{rad}
A. Radomskii, \href{https://arxiv.org/abs/2610.14127v3}{Additive
complements to the primes and large gaps between Romanoff numbers},
preprint, arXiv:2610.14127v3, 1 November 2026.
\bibitem{ruzsa}
I. Z. Ruzsa,
\href{https://matwbn.icm.edu.pl/ksiazki/aa/aa86/aa8638.pdf}{On the additive
completion of primes}, \emph{Acta Arith.} \textbf{86} (1998), 269--275.
\bibitem{wolke}
D. Wolke, \href{https://doi.org/10.1006/jnth.1996.0094}{On a problem
of Erd\H{o}s in additive number theory}, \emph{J. Number Theory}
\textbf{59} (1996), 209--213.
\end{thebibliography}
\end{document}